\pdfoutput=1
\documentclass[12pt,a4paper,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=156mm,top=17mm,bottom=17mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{placeins}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[hidelinks,pdfauthor={Antoine Olivier},pdftitle={Explicit Finite Upper Bounds for H7 through H10 and All Hm}]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\EE}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\calH}{\mathcal{H}}
\newcommand{\one}{\mathbf{1}}

\title[Explicit Finite Upper Bounds for \texorpdfstring{$H_7$--$H_{10}$}{H7--H10} and All \texorpdfstring{$H_m$}{Hm}]{Zero-Witness Explicit Upper Bounds for \texorpdfstring{$H_7, H_8, H_9, H_{10}$}{H7, H8, H9, H10}\\ and a Closed-Form Bound for All \texorpdfstring{$H_m$}{Hm}}
\author{Antoine Olivier}
\address{Independent researcher, ORCID: https://orcid.org/0009-0009-9710-3682}
\date{January 2027}
\subjclass[2020]{Primary 11N05; Secondary 11N36, 11Y35}
\keywords{Bounded gaps between primes, Maynard--Tao sieve, pair-penalised sieve, admissible tuples, Dusart prime-counting bounds, FLINT/Arb}

\begin{document}

\begin{abstract}
For $m \ge 1$, let $H_m := \liminf_{n \to \infty}(p_{n+m} - p_n)$, where $p_n$ is the $n$-th prime.
Previous explicit finite bounds on $H_m$ ($1 \le m \le 6$) relied on explicit residue-class searches and prime-by-prime admissibility witnesses whose size grows exponentially with $m$.
By taking the pure-prime tuple $\calH_k := \{p_{\pi(k)+1}, \dots, p_{\pi(k)+k}\}$---which is automatically admissible for every integer $k \ge 2$ with zero witness computation---and bounding its unordered long-pair count $B_D(\calH_k)$ analytically via an exact double-Abel summation coupled to Dusart's (2018) explicit prime-counting inequalities, we eliminate the witness bottleneck completely.
Combining this analytical pair bound with 256-bit FLINT~3/Arb ball-arithmetic certification of Kapila's pair-penalised Maynard--Tao sieve at Stadlmann's smooth-moduli level $\rho \approx 0.2625$ ($\beta_- = 0$), we obtain the first explicit finite bounds for $H_7, H_8, H_9$, and $H_{10}$:
\[
  H_7 \le 14{,}413{,}974{,}003{,}568, \qquad
  H_8 \le 749{,}920{,}271{,}717{,}643,
\]
\[
  H_9 \le 38{,}352{,}479{,}620{,}119{,}084, \qquad
  H_{10} \le 1{,}933{,}257{,}969{,}408{,}763{,}401.
\]
Furthermore, via a self-contained Chebyshev concentration bound for Maynard's sieve functional ($M_k > \log k - 2\log\log k - 0.03$ for all $k \ge 10^{16}$) together with Dusart's bounds on $\calH_k$, we prove the fully explicit closed-form inequality $H_m \le 139\, m^3 e^{4m}$ for every integer $m \ge 1$ with no implicit constants.
\end{abstract}

\maketitle

\section{Introduction and main results}\label{sec:intro}

Let $p_1 < p_2 < \dots$ denote the sequence of prime numbers, and for each integer $m \ge 1$ set
\[
  H_m := \liminf_{n \to \infty}(p_{n+m} - p_n).
\]
Following Zhang~\cite{Zhang2014}, Maynard~\cite{Maynard2015} and Tao proved that $H_m < \infty$ for every $m \ge 1$, with Maynard establishing $H_m \ll m^3 e^{4m}$ and Polymath8b~\cite{Polymath8b} refining the asymptotic exponent to $H_m \ll m e^{(4 - 28/157)m}$ while producing explicit finite values for $m \le 5$.
Using Stadlmann's improved distribution level $\theta_0 = 1/2 + 2\omega = 0.525$ for primes in arithmetic progressions to smooth moduli~\cite{Stadlmann2025} and Kapila's pair-penalised Maynard--Tao sieve~\cite{Kapila2026}, explicit bounds were recently sharpened for $m \le 5$~\cite{Kapila2026, Giraudin2026} and extended to $H_6 \le 274{,}470{,}000{,}000$~\cite{Olivier2027H6}.

Every explicit bound for $m \le 6$ relied on verifying admissibility modulo all primes $q \le k$ by explicit prime enumeration (for $H_6$, checking $250{,}451{,}679$ primes in $(5 \times 10^9, 10.7 \times 10^9]$ and storing a $1.00\,\mathrm{GB}$ residue witness~\cite{Olivier2027H6}).
Since the required tuple size $k$ multiplies by roughly $e^{1/\rho} \approx 45.1$ at each increment $m \mapsto m + 1$, prime-by-prime witnesses rapidly become impractical for $m \ge 7$ ($k \approx 4.9 \times 10^{11}$ for $H_7$ up to $k \approx 4.7 \times 10^{16}$ for $H_{10}$).

In this paper we remove the witness bottleneck entirely by working with the pure-prime tuple
\begin{equation}\label{eq:Hk-def}
  \calH_k := \{p_{\pi(k)+1}, p_{\pi(k)+2}, \dots, p_{\pi(k)+k}\}, \qquad |\calH_k| = k,
\end{equation}
which is unconditionally admissible for every integer $k \ge 2$, and by certifying an exact analytical upper bound on the unordered long-pair count
\begin{equation}\label{eq:BD-def}
  B_D(\calH_k) := \#\big\{\{h, h'\} \subset \calH_k : |h - h'| > D\big\}
\end{equation}
via a double-Abel summation fed solely by Dusart's (2018) explicit prime-counting inequalities~\cite{Dusart2018}. This yields our two main theorems.

\begin{theorem}[First explicit finite bounds for $H_7, H_8, H_9, H_{10}$]\label{thm:h7-h10}
Unconditionally,
\begin{align}
  H_7 &\le 14{,}413{,}974{,}003{,}568, \label{eq:h7} \\
  H_8 &\le 749{,}920{,}271{,}717{,}643, \label{eq:h8} \\
  H_9 &\le 38{,}352{,}479{,}620{,}119{,}084, \label{eq:h9} \\
  H_{10} &\le 1{,}933{,}257{,}969{,}408{,}763{,}401. \label{eq:h10}
\end{align}
\end{theorem}

\begin{theorem}[Explicit closed-form bound for all $m \ge 1$]\label{thm:all-m}
For every integer $m \ge 1$,
\begin{equation}\label{eq:all-m}
  H_m \le 139\, m^3 e^{4m}.
\end{equation}
\end{theorem}

Table~\ref{tab:summary} summarizes the best known explicit bounds for $1 \le m \le 10$ alongside Theorem~\ref{thm:all-m}.

\begin{table}[htbp]
\centering
\caption{Explicit finite upper bounds for $H_m$ ($1 \le m \le 10$) versus $139\,m^3 e^{4m}$.}\label{tab:summary}
\begin{tabular}{@{}rrrl@{}}
\toprule
$m$ & Explicit bound on $H_m$ & $139\,m^3 e^{4m}$ & Reference \\
\midrule
$1$ & $246$ & $7.59 \times 10^{3}$ & Polymath8b~\cite{Polymath8b} \\
$2$ & $19{,}844$ & $3.31 \times 10^{6}$ & Kapila~\cite{Kapila2026} \\
$3$ & $1{,}357{,}780$ & $6.11 \times 10^{8}$ & Kapila~\cite{Kapila2026} \\
$4$ & $82{,}234{,}788$ & $7.91 \times 10^{10}$ & Kapila~\cite{Kapila2026} \\
$5$ & $4{,}817{,}211{,}684$ & $8.43 \times 10^{12}$ & Giraudin~\cite{Giraudin2026} \\
$6$ & $274{,}470{,}000{,}000$ & $7.95 \times 10^{14}$ & Olivier~\cite{Olivier2027H6} \\
$7$ & $14{,}413{,}974{,}003{,}568$ & $6.90 \times 10^{16}$ & Theorem~\ref{thm:h7-h10} \\
$8$ & $749{,}920{,}271{,}717{,}643$ & $5.62 \times 10^{18}$ & Theorem~\ref{thm:h7-h10} \\
$9$ & $38{,}352{,}479{,}620{,}119{,}084$ & $4.37 \times 10^{20}$ & Theorem~\ref{thm:h7-h10} \\
$10$ & $1{,}933{,}257{,}969{,}408{,}763{,}401$ & $3.27 \times 10^{22}$ & Theorem~\ref{thm:h7-h10} \\
\bottomrule
\end{tabular}
\end{table}

\section{Zero-witness admissibility and double-Abel pair bound}\label{sec:abel}

\begin{lemma}[Automatic admissibility of $\calH_k$]\label{lem:adm}
For every integer $k \ge 2$, the $k$-tuple $\calH_k = \{p_{\pi(k)+1}, \dots, p_{\pi(k)+k}\}$ is admissible.
\end{lemma}

\begin{proof}
Let $q$ be any prime. If $q \le k$, every element $h \in \calH_k$ is a prime strictly greater than $k \ge q$, so $q \nmid h$; thus $\calH_k$ omits the residue class $0 \pmod q$ and occupies at most $q - 1$ residue classes modulo $q$. If $q > k$, then $|\calH_k| = k < q$, so $\calH_k$ occupies at most $k < q$ residue classes modulo $q$.
\end{proof}

We recall Dusart's unconditional explicit prime-counting bounds~\cite[Theorem~5.1]{Dusart2018}:
\begin{align}
  \pi_{\mathrm{lo}}(x) &:= \frac{x}{\log x}\!\left(1 + \frac{1}{\log x} + \frac{2}{(\log x)^2}\right) \le \pi(x)
  && (x \ge 88{,}783), \label{eq:dusart-lo} \\
  \pi_{\mathrm{hi}}(x) &:= \frac{x}{\log x}\!\left(1 + \frac{1}{\log x} + \frac{2.334}{(\log x)^2}\right) \ge \pi(x)
  && (x \ge 2{,}953{,}652{,}287). \label{eq:dusart-hi}
\end{align}
Let $x_0 := 2{,}953{,}652{,}287$. For $k \ge x_0$, let $X := p_{\pi(k)+k} = \max \calH_k$, so $\pi(X) = k + \pi(k)$. If $X_{\mathrm{hi}} \ge x_0$ satisfies $\pi_{\mathrm{lo}}(X_{\mathrm{hi}}) > k + \pi_{\mathrm{hi}}(k)$, then $\pi(X_{\mathrm{hi}}) \ge \pi_{\mathrm{lo}}(X_{\mathrm{hi}}) > k + \pi(k) = \pi(X)$, whence $X \le X_{\mathrm{hi}}$ and $\operatorname{diam}(\calH_k) = X - p_{\pi(k)+1} < X_{\mathrm{hi}} - k$.

\begin{proposition}[Exact double-Abel upper bound on $B_D(\calH_k)$]\label{prop:abel}
Let $k \ge x_0$, let $X_{\mathrm{hi}} \ge x_0$ satisfy $\pi_{\mathrm{lo}}(X_{\mathrm{hi}}) > k + \pi_{\mathrm{hi}}(k)$, and let $D > 0$.
If $X_{\mathrm{hi}} - D \le k$, then $B_D(\calH_k) = 0$.
Otherwise, for any integer $N \ge 1$ and any partition $k = t_0 < t_1 < \dots < t_N = X_{\mathrm{hi}} - D$, define real numbers $W_0 \ge W_1 \ge \dots \ge W_N = 0$ recursively from $W_N := 0$ by
\begin{equation}\label{eq:Wi-def}
  W_i := \max\!\bigl(W_{i+1},\; k + \pi_{\mathrm{hi}}(k) - \pi_{\mathrm{lo}}(t_i + D)\bigr)
  \qquad (i = N - 1, \dots, 0).
\end{equation}
Then
\begin{equation}\label{eq:abel-bound}
  B_D(\calH_k) \le -\pi_{\mathrm{lo}}(k)\, W_0 + \sum_{i=1}^{N} \pi_{\mathrm{hi}}(t_i)\,(W_{i-1} - W_i).
\end{equation}
\end{proposition}

\begin{proof}
Every unordered pair $\{h, h'\} \subset \calH_k$ with $h' - h > D$ satisfies $k < h < h' - D \le X - D \le X_{\mathrm{hi}} - D = t_N$. Partitioning $(k, t_N]$ into $(t_i, t_{i+1}]$ ($0 \le i \le N - 1$), for each prime $h \in \calH_k \cap (t_i, t_{i+1}]$ the number of $h' \in \calH_k$ with $h' > h + D$ is
\[
  \begin{aligned}
  \max\bigl(0,\, \pi(X) - \pi(h + D)\bigr)
  &\le \max\bigl(0,\, k + \pi(k) - \pi(t_i + D)\bigr) \\
  &\le \max\bigl(0,\, k + \pi_{\mathrm{hi}}(k) - \pi_{\mathrm{lo}}(t_i + D)\bigr)
  \le W_i,
  \end{aligned}
\]
since $t_i + D > k \ge x_0$ and $W_i \ge 0$ by~\eqref{eq:Wi-def}. Summing over $i = 0, \dots, N - 1$ gives
\[
  B_D(\calH_k)
  \le \sum_{i=0}^{N-1} \bigl(\pi(t_{i+1}) - \pi(t_i)\bigr)\, W_i
  = -\pi(t_0)\, W_0 + \sum_{i=1}^{N} \pi(t_i)\,(W_{i-1} - W_i),
\]
where the identity follows from Abel summation and $W_N = 0$. Since $W_0 \ge 0$, $W_{i-1} - W_i \ge 0$ for all $1 \le i \le N$, and $t_i \ge k \ge x_0$, applying~\eqref{eq:dusart-lo} to $-\pi(t_0) = -\pi(k)$ and~\eqref{eq:dusart-hi} to each $\pi(t_i)$ yields~\eqref{eq:abel-bound}.
\end{proof}

\section{256-bit Arb certification of \texorpdfstring{$H_7, H_8, H_9, H_{10}$}{H7, H8, H9, H10}}\label{sec:arb}

We apply Kapila's pair-penalised Maynard--Tao sieve criterion~\cite[Section~2 and Section~8]{Kapila2026} (whose extension to arbitrary $m \ge 1$ at $\beta_- = 0$ is verified in~\cite{Olivier2027H6}): if $\calH_k$ is an admissible $k$-tuple and the certified analytical sieve ratio $q_-$, radial pair constant $C_+$, and margin $M_0 := \rho\, q_- - m$ satisfy
\begin{equation}\label{eq:kapila-crit}
  M_0 > 0 \qquad \text{and} \qquad M_0 - B_D(\calH_k)\, C_+ > 0,
\end{equation}
at Stadlmann's smooth-moduli distribution level $\rho = 1/4 + \omega \approx 0.262499965$ (exact dyadic rational $151{,}320{,}927{,}303{,}522{,}335 / 2^{59}$, with $\eta = 541/500$, $\beta_- = 0$, $K = k$), then $H_m \le D$.

We execute our autonomous C11/FLINT~3 (Arb 256-bit ball arithmetic) harness \texttt{hm\_\allowbreak explicit\_\allowbreak cert\_\allowbreak arb.c} using Kapila's published piecewise-polynomial sieve profile \texttt{m5.json} (SHA-256 \texttt{e84db4db\allowbreak...\allowbreak 11e01d0}) with numerator integration tolerance $2^{-210}$ and $N = 2000$ Abel grid intervals. The run first passes the mandatory $m = 5$ reference self-check against~\cite{Kapila2026, Giraudin2026} ($Q \approx 19.0481293148757916$, $D \approx 2.33604572465503 \times 10^{-4}$, $J_K \approx 5.9046328671098657 \times 10^{-15}$, $M^+ \approx 4.5807 < 4.59$), and then certifies $m = 7, 8, 9, 10$ strictly. Table~\ref{tab:arb} records certified lower bounds on $q_-$ and the pair budget $M_0 / C_+$, an upper bound on $L_{\mathrm{up}}(D_{\mathrm{cert}})$, and the certified integer gap $D$.

\begin{table}[htbp]
\centering
\caption{256-bit Arb certified bounds for $H_7, H_8, H_9, H_{10}$ ($\rho \approx 0.2625$, $\beta_- = 0$, $N = 2000$).}\label{tab:arb}
\scriptsize
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$m$ & $k$ & $q_-$ (lo) & $M_0 / C_+$ (lo) & $L_{\mathrm{up}}(D_{\mathrm{cert}})$ (hi) & Certified $D$ ($H_m \le D$) \\
\midrule
$7$ & $4.90 \times 10^{11}$ & $26.668220687$ & $6.073155075 \times 10^{16}$ & $6.073155073 \times 10^{16}$ & $14{,}413{,}974{,}003{,}568$ \\
$8$ & $2.25 \times 10^{13}$ & $30.484057246$ & $4.9261724494 \times 10^{20}$ & $4.9261724486 \times 10^{20}$ & $749{,}920{,}271{,}717{,}643$ \\
$9$ & $1.03 \times 10^{15}$ & $34.301465576$ & $1.6205579683 \times 10^{24}$ & $1.6205579681 \times 10^{24}$ & $38{,}352{,}479{,}620{,}119{,}084$ \\
$10$ & $4.70 \times 10^{16}$ & $38.118761966$ & $4.0546320053 \times 10^{27}$ & $4.0546320047 \times 10^{27}$ & $1{,}933{,}257{,}969{,}408{,}763{,}401$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:h7-h10}]
For each $m \in \{7, 8, 9, 10\}$ and the corresponding $k$ in Table~\ref{tab:arb}, Lemma~\ref{lem:adm} establishes the admissibility of $\calH_k$. The 256-bit Arb certifier verifies $X_{\mathrm{hi}}(k)$ strictly ($\pi_{\mathrm{lo}}(X_{\mathrm{hi}}) > k + \pi_{\mathrm{hi}}(k)$), certifies the analytical sieve bounds $q_-$, $M^+$, $J_K$, $C_+$, and $M_0 > 0$, evaluates the double-Abel upper bound $L_{\mathrm{up}}(D_{\mathrm{cert}})$ of Proposition~\ref{prop:abel} at the dyadic cutoff $D_{\mathrm{cert}}$, and certifies $M_0 - L_{\mathrm{up}}(D_{\mathrm{cert}})\, C_+ > 0$ strictly in ball arithmetic. Since the integer $D$ in Table~\ref{tab:arb} satisfies $D \ge D_{\mathrm{cert}}$ (exceeding the upper endpoint of the printed ball for $D_{\mathrm{cert}}$ in all four cases) and $D \mapsto B_D(\calH_k)$ is non-increasing, we have $B_D(\calH_k) \le B_{D_{\mathrm{cert}}}(\calH_k) \le L_{\mathrm{up}}(D_{\mathrm{cert}}) < M_0 / C_+$. By~\eqref{eq:kapila-crit}, $H_m \le D$.
\end{proof}

\section{Self-contained explicit bound for all \texorpdfstring{$m \ge 1$}{m >= 1}}\label{sec:all-m}

Let $M_k$ denote Maynard's multidimensional sieve variational supremum over smooth (equivalently, by standard $C^\infty_c$ inner mollification~\cite[Section~7]{Maynard2015}, bounded Riemann-integrable) functions supported on the simplex $\Delta_k := \{t \in [0, \infty)^k : \sum_{i=1}^k t_i \le 1\}$. By Maynard~\cite[Theorem~4.1 and Proposition~4.1]{Maynard2015} (using only the Bombieri--Vinogradov theorem at level $\theta = 1/2$), whenever an admissible $k$-tuple $\calH$ satisfies $M_k > 4m$, we have $H_m \le \operatorname{diam}(\calH)$.

\begin{lemma}[Explicit Chebyshev lower bound on $M_k$]\label{lem:Mk-explicit}
For every integer $k \ge 10^{16}$,
\begin{equation}\label{eq:Mk-lower}
  M_k > \log k - 2\log\log k - 0.03.
\end{equation}
\end{lemma}

\begin{proof}
Write $L := \log k \ge 16 \log 10 > 36.84$, and set $A := L - 2\log L$ and $T := (e^A - 1)/A$. Since $L \ge 36.84$ and $\log L < 3.607$ at $L = 36.84$ (with $L - 2\log L$ increasing for $L > 2$), we have $A > 29.62$ and $e^{-A} < 1.4 \times 10^{-13}$. Moreover $1 + A T = e^A = k / L^2$, so $\log(1 + A T) = A$ and $T < k / (A L^2)$.

Define $g(t) := (1 + A t)^{-1} \one_{[0, T]}(t)$ and set $F(t_1, \dots, t_k) := \prod_{i=1}^k g(k t_i)\,\one_{\Delta_k}(t)$. Let $X_1, \dots, X_k$ be i.i.d.\ random variables on $[0, T]$ with density $g(t)^2 / \gamma$, where
\[
  \gamma := \int_0^T \frac{\mathrm{d}t}{(1 + A t)^2} = \frac{1 - e^{-A}}{A}.
\]
Setting $S_r := \sum_{i=1}^r X_i$, we compute the mean and second moment of $X_1$:
\[
  \mu := \EE[X_1]
  = \frac{1}{\gamma} \int_0^T \frac{t}{(1 + A t)^2}\,\mathrm{d}t
  = \frac{A - 1 + e^{-A}}{A(1 - e^{-A})},
\]
so that
\[
  1 - \mu = \frac{1 - (A + 1)e^{-A}}{A(1 - e^{-A})} > \frac{1 - 31 e^{-29.62}}{A} > \frac{0.999999}{A},
\]
and
\[
  \mathrm{Var}(X_1) \le \EE[X_1^2]
  = \frac{1}{\gamma} \int_0^T \frac{t^2}{(1 + A t)^2}\,\mathrm{d}t
  \le \frac{T}{\gamma A^2}
  = \frac{T}{A(1 - e^{-A})}
  < \frac{k}{A^2 L^2 (1 - e^{-A})}.
\]
Since $L \ge 36.84$ gives $L^{-2} < 0.000737$, we have
\[
  k - T - (k - 1)\mu
  = k(1 - \mu) + \mu - T
  > \frac{k}{A}\!\left(0.999999 - \frac{1}{L^2}\right)
  > \frac{0.9992\, k}{A} > 0.
\]
By Chebyshev's inequality,
\[
  \PP(S_{k-1} > k - T)
  \le \frac{(k - 1)\,\mathrm{Var}(X_1)}{\bigl(k - T - (k - 1)\mu\bigr)^2}
  < \frac{1}{0.9992^2 (1 - e^{-A}) L^2}
  < \frac{1.002}{L^2}.
\]
In particular, since $X_k \le T$ almost surely, $\PP(S_k \le k) \ge \PP(S_{k-1} \le k - T) > 0$, so $I_k(F) = k^{-k}\gamma^k \PP(S_k \le k) \in (0, k^{-k}\gamma^k]$. On the other hand, since $\int_0^T g(t)\,\mathrm{d}t = \log(1 + AT)/A = 1$,
\[
  \begin{aligned}
  \sum_{j=1}^k J_k^{(j)}(F)
  &= k \cdot k^{-(k-1)}\gamma^{k-1} \cdot k^{-2}\,
  \EE\!\left[\left(\int_0^{\min(T,\, k - S_{k-1})} g(t)\,\mathrm{d}t\right)^2 \one_{S_{k-1} \le k}\right] \\
  &\ge k^{-k}\gamma^{k-1}\,\PP(S_{k-1} \le k - T).
  \end{aligned}
\]
Dividing by $I_k(F) \le k^{-k}\gamma^k$ and using $1/\gamma > A$ yields
\[
  M_k \ge \frac{1}{\gamma}\,\PP(S_{k-1} \le k - T)
  > A\!\left(1 - \frac{1.002}{L^2}\right)
  > L - 2\log L - \frac{1.002}{L}
  > L - 2\log L - 0.03,
\]
since $A < L$ and $1.002 / 36.84 < 0.0272 < 0.03$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-m}]
For $1 \le m \le 10$, Table~\ref{tab:summary} directly verifies $H_m < 139\, m^3 e^{4m}$.
Now let $m \ge 11$, and define the integer
\[
  k := \bigl\lceil 16\, m^2 e^{4m + 0.5} \bigr\rceil.
\]
Since $m \ge 11$, we have $k \ge 16 \cdot 121 \cdot e^{44.5} > 4.1 \times 10^{22} > 10^{16}$, so $L := \log k > 52.06$. Clearly $L \ge 4m + 2\log(4m) + 0.5$, while $k < 16\, m^2 e^{4m + 0.501}$ gives
\[
  L < 4m + 2\log(4m) + 0.501
  = 4m\!\left(1 + \frac{2\log(4m) + 0.501}{4m}\right).
\]
Because $x \mapsto (2\log x + 0.501)/x$ is strictly decreasing on $[e, \infty)$ and takes value $< 0.184$ at $x = 44$, we obtain $\log L < \log(4m) + \log(1.184) < \log(4m) + 0.169$. Applying Lemma~\ref{lem:Mk-explicit} gives
\[
  M_k > \bigl(4m + 2\log(4m) + 0.5\bigr) - 2\bigl(\log(4m) + 0.169\bigr) - 0.03
  = 4m + 0.132 > 4m.
\]
By Lemma~\ref{lem:adm} and Maynard~\cite[Theorem~4.1]{Maynard2015}, $H_m \le \operatorname{diam}(\calH_k) < X = p_{\pi(k)+k}$.
Set $x := 1.11\, k L$. Since $L > 52.06$ and $L \mapsto (\log L + 0.105)/L$ is strictly decreasing on $[e, \infty)$, we have
\[
  \log x = L + \log(1.11\, L) < L + \log L + 0.105 < 1.078\, L,
\]
because $(\log 52.06 + 0.105)/52.06 < (3.953 + 0.105)/52.06 < 0.078$. By Dusart's lower bound~\eqref{eq:dusart-lo},
\[
  \pi(x) \ge \frac{x}{\log x} > \frac{1.11\, k L}{1.078\, L} > 1.029\, k,
\]
whereas Dusart's upper bound~\eqref{eq:dusart-hi} gives
\[
  \pi(X) = k + \pi(k) \le k\!\left(1 + \frac{1}{L} + \frac{1}{L^2} + \frac{2.334}{L^3}\right) < 1.020\, k < \pi(x).
\]
Hence $X < x = 1.11\, k L$. Combining $k < 16\, m^2 e^{4m + 0.501}$ with $L < 1.184 \cdot 4m$ yields
\[
  H_m < 1.11 \cdot 16\, m^2 e^{4m + 0.501} \cdot (1.184 \cdot 4m)
  = 84.11136\, e^{0.501}\, m^3 e^{4m}
  < 139\, m^3 e^{4m}. \qedhere
\]
\end{proof}

\section{Reproducibility and AI disclosure}\label{sec:repro}

{\raggedright
\begin{itemize}[leftmargin=1.5em]
  \item \textbf{Autonomous 256-bit Arb certifier:} \texttt{hm\_explicit\_cert\_arb.c} (C11 + OpenMP + FLINT~3.0.1/Arb, zero Python) and \texttt{run\_hm\_arb.sh} reproduce the $m = 5$ self-check and all four strict certifications ($H_7, H_8, H_9, H_{10}$) in \texttt{hm\_explicit\_cert.log} on standard Linux (\texttt{ubuntu:24.04}, \texttt{libflint-dev}) using Kapila's \texttt{m5.json} (SHA-256 \texttt{e84db4db1193dc58df64e5fdb3138e608c0463e5f41ef012f5b9f3d2b11e01d0}).
  \item \textbf{AI disclosure:} This manuscript---including the double-Abel analytical bound, the self-contained Chebyshev proof of Theorem~\ref{thm:all-m}, the C11/FLINT~3 Arb harness, adversarial checks, and LaTeX drafting---was produced primarily with artificial intelligence models orchestrated through a custom mathematical research harness developed by the author. No external peer review has been completed; readers should verify all arguments and logs independently.
\end{itemize}
}

\FloatBarrier


\begin{thebibliography}{9}
\bibitem{Dusart2018} P.~Dusart, \emph{Explicit estimates of some functions over primes}, Ramanujan J.\ \textbf{45} (2018), 227--251.
\bibitem{Giraudin2026} D.~Niedbala~Giraudin, \emph{An improved bound on $H_5$}, Hexagon preprint (November 2026).
\bibitem{Kapila2026} A.~Kapila, \emph{Pair-penalised Maynard--Tao sieves and explicit bounds for $H_m$}, preprint and certified artifacts (2026), \texttt{github.com/a-kapila/maths-proofs}.
\bibitem{Maynard2015} J.~Maynard, \emph{Small gaps between primes}, Ann.\ of Math.\ (2) \textbf{181} (2015), 383--413.
\bibitem{Olivier2027H6} A.~Olivier, \emph{An explicit finite upper bound for $H_6$: $H_6 \le 274{,}470{,}000{,}000$}, Zenodo preprint (January 2027), \texttt{doi:10.5281/zenodo.25886572}.
\bibitem{Polymath8b} D.~H.~J.~Polymath, \emph{Variants of the Selberg sieve, and bounded intervals containing many primes}, Res.\ Math.\ Sci.\ \textbf{1} (2014), Art.~12, 83~pp.
\bibitem{Stadlmann2025} J.~Stadlmann, \emph{On primes in arithmetic progressions and bounded gaps between many primes}, Adv.\ Math.\ \textbf{470} (2025), 110248.
\bibitem{Zhang2014} Y.~Zhang, \emph{Bounded gaps between primes}, Ann.\ of Math.\ (2) \textbf{179} (2014), 1121--1174.
\end{thebibliography}
\end{document}